\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fill's stronger spectral gap conjecture is false}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\circ}
\newcommand{\file}[1]{\texttt{#1}}

\title{Fill's stronger spectral gap conjecture is false}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{60J10, 15A18, 60C05}
\keywords{adjacent transposition, biased permutation, spectral gap, Markov chain, computer-assisted proof}

\begin{document}

\begin{abstract}
The biased adjacent transposition chain on the orders of $n$ labels picks two neighbors at random and puts the
labels $i$ and $j$ in the order $i,j$ with probability $p_{ij}$. In notes from 2003 Fill conjectured that among
all regular vectors $p$ the spectral gap is smallest when all $p_{ij}$ are $1/2$. Greaves and Zhu proved this in
2026. The notes also contain a stronger conjecture: on the straight line from a regular vector to the vector with
all entries $1/2$ the gap is nonincreasing and convex. We show that both parts of it are false. The gap is not
convex for the regular vector with $n=4$, $p_{14}=p_{24}=p_{34}=99/100$ and $p_{12}=p_{13}=p_{23}=1/2$. It is not
nonincreasing for a regular vector with $n=7$ that has ten entries $99/100$ and eleven entries $1/2$. The proof
for $n=4$ can be checked by hand. The proof for $n=7$ reduces the lower bound to matrices with $840$ and $1680$
rows and uses a certificate in whole numbers, which a short program checks in a few seconds. For $n\le3$ the
stronger conjecture is true.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The chain}

Let $n\ge2$. For every two different labels $i,j\in\{1,\dots,n\}$ let $p_{ij}$ be a number with $0<p_{ij}<1$ and
$p_{ij}+p_{ji}=1$. The \emph{biased adjacent transposition chain} is the following Markov chain on the $n!$ orders
$x=(x_1,\dots,x_n)$ of the labels. One step chooses $r\in\{1,\dots,n-1\}$ uniformly at random. If $i$ and $j$ are
the labels at the places $r$ and $r+1$, it puts them in the order $i,j$ with probability $p_{ij}$ and in the order
$j,i$ with probability $p_{ji}$, whatever their order was before. The chain comes from the analysis of
self-organizing lists \cite{Fill}. Its transition matrix $K$ is reversible with respect to the distribution
\begin{equation}\label{eq:pi}
  \pi(x)=\frac1Z\prod_{1\le r<s\le n}p_{x_rx_s},
\end{equation}
where $Z$ is a constant. So the eigenvalues of $K$ are real. The largest one is $1$, and it is simple. The
\emph{gap} $\lambda_K$ is $1$ minus the second largest eigenvalue of $K$.

Following Fill \cite{Fill} we call the vector $p=(p_{ij})_{i<j}$ \emph{regular} if
\begin{equation}\label{eq:regular}
  \begin{gathered}
  p_{i-1,i}\ge\tfrac12\quad(2\le i\le n),\qquad p_{i-1,j}\ge p_{ij}\quad(2\le i<j\le n),\\
  p_{i,j+1}\ge p_{ij}\quad(1\le i<j\le n-1).
  \end{gathered}
\end{equation}
If the numbers $p_{ij}$ with $i<j$ are written in a triangle with rows $i$ and columns $j$, this says that they do
not decrease from left to right and from bottom to top, and that all of them are at least $1/2$. Let $p_*$ be the
vector with all entries $1/2$.

\subsection{Fill's conjectures}

In notes from 2003, posted in 2025, Fill \cite{Fill} conjectured that among all regular vectors the gap
is smallest for $p_*$. Its value there is $(1-\cos(\pi/n))/(n-1)$, see Wilson \cite[Table 1]{Wilson}. This
conjecture is true. Greaves and Zhu proved it in 2026 \cite[Corollary 1.3]{GZ}. It follows from a lower bound for
the gap of an arbitrary vector $p$ \cite[Theorem 1.1]{GZ}. Fill also predicted at which regular vectors the
minimum is attained and what the multiplicity of the second largest eigenvalue is there. This was proved by Jain
and Mizgerd \cite[Theorem 1.8]{JM} and in the second version of the paper of Greaves and Zhu \cite[Theorems 1.4
and 1.5]{GZ}. Gheissari, Lee and Vigoda \cite{GLV} showed that the mixing time is of the order $n^2$ if all
$p_{ij}$ with $i<j$ are larger than $1/2$ by a fixed amount. For this they do not need the last two conditions in
\eqref{eq:regular}.

The present paper is about a stronger statement in the same notes. For a regular vector $p$ and $0\le t\le1$ let
\begin{equation}\label{eq:ray}
  p(t)=(1-t)\,p+t\,p_*,
\end{equation}
and let $K(t)$ be the transition matrix that belongs to $p(t)$. The regular vectors form a convex set, so all
$p(t)$ are regular. The conjecture that was proved by Greaves and Zhu compares $t=0$ with $t=1$. In item (d) of
the list of stronger conjectures Fill reports that numerical evidence leads to more, namely that
\begin{quote}
the gap $\lambda_{K(t)}$ is nonincreasing (and also convex) in $t\in[0,1]$.
\end{quote}

\begin{conjecture}[Fill {\cite[Stronger conjectures, item (d)]{Fill}}]\label{conj:d}
For every regular vector $p$ the function $t\mapsto\lambda_{K(t)}$ is nonincreasing and convex on $[0,1]$.
\end{conjecture}

By the theorem of Greaves and Zhu this function has its minimum at $t=1$. A convex function on $[0,1]$ with its
minimum at $1$ is nonincreasing. So the convexity is the stronger one of the two claims. Item (a) of the same list
has an example with $n=4$ in which the gap gets smaller when the single entry $p_{12}$ grows. Item (d) is the kind
of monotonicity that was left after this example. We found no mention of it in \cite{GLV,GZ,JM}.

\subsection{Results}

\begin{theorem}\label{thm:four}
Let $n=4$, $p_{14}=p_{24}=p_{34}=99/100$ and $p_{12}=p_{13}=p_{23}=1/2$. This vector is regular, and
\[
  \tfrac12\bigl(\lambda_{K(0)}+\lambda_{K(3/49)}\bigr)<\lambda_{K(3/98)} .
\]
So $\lambda_{K(t)}$ is not a convex function of $t$.
\end{theorem}

\begin{theorem}\label{thm:seven}
Let $n=7$, let $p_{ij}=99/100$ for the ten pairs
\[
  (1,3),\ (1,4),\ (1,5),\ (1,6),\ (1,7),\ (2,6),\ (2,7),\ (3,7),\ (4,7),\ (5,7),
\]
and let $p_{ij}=1/2$ for the other eleven pairs $i<j$. This vector is regular, and
$\lambda_{K(0)}<\lambda_{K(3/49)}$. So $\lambda_{K(t)}$ is not a nonincreasing function of $t$.
\end{theorem}

Hence both parts of Conjecture~\ref{conj:d} are false. The effect in Theorem~\ref{thm:seven} is small: the gap
grows by $0.1$ percent. By the remark after Conjecture~\ref{conj:d} the vector of Theorem~\ref{thm:seven} is also
an example with $n=7$ in which the gap is not convex.

For $n\le3$ Conjecture~\ref{conj:d} is true. For $n=2$ the gap is always $1$. For $n=3$ Fill gives the formula
$\lambda_K=\frac12\bigl(1-(p_{12}p_{23}p_{31}+p_{32}p_{21}p_{13})^{1/2}\bigr)$. If we write $p_{12}=\frac12+a$,
$p_{23}=\frac12+b$ and $p_{13}=\frac12+c$, the sum under the root is $\frac14-D$ with $D=(a+b)c-ab$. For a regular
vector $0\le a\le c$ and $0\le b\le c$, so $D\ge bc\ge0$. On the way from $p$ to $p_*$ the numbers $a,b,c$ are
multiplied by $1-t$, and therefore $\lambda_{K(t)}=\frac12-\frac12\bigl(\frac14-(1-t)^2D\bigr)^{1/2}$. This is a
nonincreasing convex function of $t$. So $n=4$ is the smallest number of labels for which the convexity can fail.
We do not know whether $n=7$ is the smallest number for the monotonicity, see Section~\ref{sec:open}.

The two proofs are of different kinds. The one of Theorem~\ref{thm:four} in Section~\ref{sec:four} can be followed
with a pocket calculator, and Proposition~\ref{prop:limit} gives a second proof, without decimals, that the
convexity fails for $n=4$. The proof of Theorem~\ref{thm:seven} in Section~\ref{sec:seven} rests on a computation
with whole numbers. We say there exactly what is computed. The ancillary file \file{verify.py} does this in a few
seconds.

\section{Tools}\label{sec:tools}

\subsection{The operator $L$}

For an order $x$ and $1\le r\le n-1$ let $x^r$ be the order that arises from $x$ by the exchange of $x_r$ and
$x_{r+1}$. Let $L=(n-1)(1-K)$, as an operator on real functions of the orders:
\begin{equation}\label{eq:L}
  (Lf)(x)=\sum_{r=1}^{n-1}p_{x_{r+1}x_r}\bigl(f(x)-f(x^r)\bigr).
\end{equation}
We call $p_{x_{r+1}x_r}$ the \emph{rate} of the exchange. Let $\ip fg=\sum_x\pi(x)f(x)g(x)$. Since $K$ is
reversible, $L$ is self-adjoint with respect to this inner product, and
\begin{equation}\label{eq:form}
  \ip f{Lf}=\frac12\sum_x\pi(x)\sum_{r=1}^{n-1}p_{x_{r+1}x_r}\bigl(f(x)-f(x^r)\bigr)^2 .
\end{equation}
The eigenvalue $0$ of $L$ is simple and belongs to the constants. The second smallest eigenvalue is
$(n-1)\lambda_K$. We shall use the theorem of Courant and Fischer in two ways. If $f\ne0$ and
$\sum_x\pi(x)f(x)=0$, then
\begin{equation}\label{eq:upper}
  (n-1)\lambda_K\le\frac{\ip f{Lf}}{\ip ff}.
\end{equation}
If $\ip f{Lf}>c\,\ip ff$ for all $f\ne0$ in a subspace of codimension $1$, then $(n-1)\lambda_K>c$.

We need the same for other quadratic forms. Let $Q$ and $N$ be quadratic forms on a real vector space of finite
dimension, and let $N$ be positive definite. The eigenvalues of the pair $(Q,N)$ are the eigenvalues of the
operator $A$ that is self-adjoint with respect to $N$ and satisfies $Q(f)=N(f,Af)$, in increasing order and with
multiplicity. They do not change when both forms are multiplied by the same positive number.

\subsection{Three labels that play the same role}

Let $C$ be a set of three labels such that $p_{ij}=1/2$ for all different $i,j\in C$, and $p_{ik}=p_{jk}$ for all
$i,j\in C$ and $k\notin C$. If we replace the three labels of $C$ in an order $x$ by the sign $\cc$, we get the
\emph{word} $w(x)$. Let $W$ be the set of the $n!/6$ words. The probability $\pi(x)$ depends only on the word, and
we write $\mu(w)$ for $\pi(x)$ if $w=w(x)$. If the places $r$ and $r+1$ of a word $w$ do not both contain the sign
$\cc$, let $w^r$ be the word after the exchange of these two places, and let $\rho_r(w)$ be the rate of this
exchange. Let $\delta_1(w)=1$ if the first and the second $\cc$ in $w$ are neighbors, and $\delta_1(w)=0$
otherwise. Let $\delta_2(w)$ be the same for the second and the third $\cc$. For real functions $h,u,v$ on $W$ let
\begin{align*}
  N_0(h)&=\sum_{w\in W}\mu(w)\,h(w)^2,\\
  Q_0(h)&=\frac12\sum_{w\in W}\mu(w)\sum_r\rho_r(w)\bigl(h(w)-h(w^r)\bigr)^2,\\
  N_1(u,v)&=N_0(u)+3N_0(v),\\
  Q_1(u,v)&=Q_0(u)+3Q_0(v)\\
  &\quad+\frac14\sum_{w\in W}\mu(w)\Bigl(\delta_1(w)\bigl(u(w)+3v(w)\bigr)^2+\delta_2(w)\bigl(u(w)-3v(w)\bigr)^2\Bigr),
\end{align*}
where $r$ runs through the places for which $w^r$ is defined.

\begin{lemma}\label{lem:reduction}
The number $(n-1)\lambda_K$ is the smaller one of the second smallest eigenvalue of $(Q_0,N_0)$ and the smallest
eigenvalue of $(Q_1,N_1)$.
\end{lemma}

\begin{proof}
For $i\in C$ let $o_i(x)=1,2,3$ if $i$ is the first, second or third label of $C$ in $x$, counted from the left.
An order $x$ is determined by its word and by the order of the labels of $C$ in $x$. An exchange of two neighbors
that are not both in $C$ changes the word only. An exchange of two neighbors in $C$ has the rate $1/2$ and changes
only the order of the labels of $C$.

We first look at functions of the order of the labels of $C$ alone. They form a space of dimension $6$. Let
$\alpha\in\RR^C$ and $g\in\RR^3$ be vectors whose entries have the sum $0$, and consider the function $\sum_{i\in
C}\alpha_ig_{o_i}$. For two such functions we have
\begin{equation}\label{eq:sum}
  \sum\Bigl(\sum_{i\in C}\alpha_ig_{o_i}\Bigr)\Bigl(\sum_{j\in C}\alpha'_jg'_{o_j}\Bigr)
  =3\,\ip\alpha{\alpha'}\ip g{g'},
\end{equation}
where the first sum is over the six orders and the brackets on the right are the usual inner products. Indeed,
$o_i$ takes every value twice, so the terms with $i=j$ give $2\ip\alpha{\alpha'}\ip g{g'}$. For $i\ne j$ the pair
$(o_i,o_j)$ takes every value with two different entries once, so the other terms give $\sum_{i\ne
j}\alpha_i\alpha'_j\sum_{k\ne l}g_kg'_l=(-\ip\alpha{\alpha'})(-\ip g{g'})$. The functions $\sum_i\alpha_ig_{o_i}$
are orthogonal to the constants, and also to the sign of the order, since the two orders with a given value of
$o_i$ have opposite signs. We choose two orthogonal vectors $\alpha$, for example $(1,-1,0)$ and $(1,1,-2)$. Then
the constants, the multiples of the sign, and for each of the two $\alpha$ the space of the functions
$\sum_i\alpha_ig_{o_i}$ are orthogonal to each other and have the dimensions $1,1,2,2$. So they span everything.

It follows that the space of all functions of $x$ is the orthogonal sum of four subspaces, which consist of the
functions
\[
  h(w(x)),\qquad \pm h(w(x)),\qquad \sum_{i\in C}\alpha_i\,g_{o_i(x)}(w(x))\quad\text{for each of the two }\alpha,
\]
where $\pm$ is the sign of the order of the labels of $C$ in $x$, and where we write $g_1=u+v$, $g_2=-2v$,
$g_3=-u+v$ with functions $u,v$ on $W$. The rate of an exchange depends only on the word and on the place $r$. So
by \eqref{eq:L} the operator $L$ maps each subspace into itself. We compute the forms.

For $f(x)=h(w(x))$ we get $\ip f{Lf}=6Q_0(h)$ and $\ip ff=6N_0(h)$, because exchanges in $C$ do not change $f$.
The constants belong to this subspace.

For $f(x)=\pm h(w(x))$ an exchange in $C$ changes the sign of $f$. Hence
\[
  \ip f{Lf}=6Q_0(h)+6\sum_{w\in W}\mu(w)\bigl(\delta_1(w)+\delta_2(w)\bigr)h(w)^2\ge6Q_1(h,0)
\]
and $\ip ff=6N_0(h)=6N_1(h,0)$. So on this subspace no eigenvalue is smaller than the smallest eigenvalue of
$(Q_1,N_1)$.

Let finally $f(x)=\sum_i\alpha_ig_{o_i(x)}(w(x))$. Since $g_1^2+g_2^2+g_3^2=2(u^2+3v^2)$, we get from
\eqref{eq:sum} that $\ip ff=6\ip\alpha\alpha N_1(u,v)$. The exchanges that are not in $C$ contribute
$6\ip\alpha\alpha(Q_0(u)+3Q_0(v))$ to $\ip f{Lf}$ in the same way. An exchange of the first two labels of $C$
interchanges $g_1$ and $g_2$ in $f$. So $f(x)-f(x^r)$ is the function that belongs to the vector
$(g_1-g_2)(1,-1,0)$, where $g_1-g_2=u+3v$. By \eqref{eq:form} and \eqref{eq:sum} the contribution of a word $w$
with $\delta_1(w)=1$ to $\ip f{Lf}$ is $\mu(w)$ times
\[
  \tfrac12\cdot\tfrac12\cdot3\,\ip\alpha\alpha\cdot2\,\bigl(u(w)+3v(w)\bigr)^2
  =6\,\ip\alpha\alpha\cdot\tfrac14\bigl(u(w)+3v(w)\bigr)^2 .
\]
For an exchange of the last two labels of $C$ we have $g_2-g_3=u-3v$ instead of $g_1-g_2$. Together this is $\ip
f{Lf}=6\ip\alpha\alpha Q_1(u,v)$.
\end{proof}

\section{Four labels}\label{sec:four}

\subsection{The forms}

Let $n=4$, $p_{14}=p_{24}=p_{34}=q$ and $p_{12}=p_{13}=p_{23}=1/2$, where $1/2\le q<1$. We write $\eps=1-q$. The
labels $1,2,3$ play the same role, so we can use Lemma~\ref{lem:reduction}. A word is given by the place
$k\in\{1,2,3,4\}$ of the label $4$. This label moves from $k$ to $k+1$ at the rate $q$ and from $k+1$ to $k$ at
the rate $\eps$. We multiply $\pi$ by a constant such that $\mu(k)=(q/\eps)^{k-1}$. The first two signs $\cc$ are
neighbors except for $k=2$, and the last two except for $k=3$. With $h_k,u_k,v_k$ for the values of the functions
$h,u,v$ we have
\begin{gather*}
  Q_0(h)=q\sum_{k=1}^3\mu(k)(h_k-h_{k+1})^2,\qquad N_1(u,v)=\sum_{k=1}^4\mu(k)(u_k^2+3v_k^2),\\
  Q_1(u,v)=Q_0(u)+3Q_0(v)+\frac14\sum_{k\ne2}\mu(k)(u_k+3v_k)^2+\frac14\sum_{k\ne3}\mu(k)(u_k-3v_k)^2 .
\end{gather*}

\begin{lemma}\label{lem:walk}
All eigenvalues of $(Q_0,N_0)$ except the eigenvalue $0$ of the constants are at least $1-2\sqrt{q\eps}$.
\end{lemma}

\begin{proof}
Let $h$ be an eigenvector for the eigenvalue $\lambda\ne0$, that is $q(h_k-h_{k+1})+\eps(h_k-h_{k-1})=\lambda h_k$
for $1\le k\le4$, where the terms with $h_0$ and $h_5$ are left out. Let $d_k=h_{k+1}-h_k$ for $k=1,2,3$, and
$d_0=d_4=0$. We subtract two consecutive equations and get $\lambda d_k=d_k-q\,d_{k+1}-\eps\,d_{k-1}$. The $d_k$
are not all $0$, since $h$ is not constant. Put $d_k=(\eps/q)^{k/2}e_k$. Then
$(1-\lambda)e_k=\sqrt{q\eps}\,(e_{k+1}+e_{k-1})$, and if we take $k$ such that $|e_k|$ is largest, we see that
$|1-\lambda|\le2\sqrt{q\eps}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:four}}

It is clear that the vector is regular. On the way from $p$ to $p_*$ the entry $q$ is
$\frac{99}{100}-\frac{49}{100}t$. For $t=0$, $3/98$ and $3/49$ we get $q=99/100$, $39/40$ and $24/25$. We show
that
\begin{equation}\label{eq:three}
  3\lambda_{K(0)}<0.4933,\qquad 3\lambda_{K(3/98)}>0.4831,\qquad 3\lambda_{K(3/49)}<0.4729 .
\end{equation}
Since $0.4933+0.4729=2\cdot0.4831$, this proves the theorem.

\begin{table}
\centering
\caption{Test functions for the two upper bounds in \eqref{eq:three}. A line that begins with $k=1,\dots,4$
contains the terms with this $k$ in the last two sums of $Q_1$, added up and with the factor
$\frac14$.}\label{tab:four}
\begin{tabular}{lrr}
\toprule
 & $q=99/100$ & $q=24/25$\\
\midrule
$(u_1,v_1)$ & $(660,30)$ & $(220,10)$\\
$(u_2,v_2)$ & $(660,60)$ & $(220,20)$\\
$(u_3,v_3)$ & $(450,-90)$ & $(150,-30)$\\
$(u_4,v_4)$ & $(270,-1)$ & $(90,-1)$\\
$\mu(1),\mu(2),\mu(3),\mu(4)$ & $1,99,9801,970299$ & $1,24,576,13824$\\
\midrule
$Q_0(u)+3Q_0(v)$ & $555889616.37$ & $3671758.08$\\
$k=1$ & $221850$ & $24650$\\
$k=2$ & $5702400$ & $153600$\\
$k=3$ & $79388100$ & $518400$\\
$k=4$ & $35371764895.5$ & $56049408$\\
\midrule
$Q_1(u,v)$ & $36012966861.87$ & $60417816.08$\\
$N_1(u,v)$ & $73005206697$ & $127770172$\\
$Q_1(u,v)/N_1(u,v)$ & $0.49329\dots$ & $0.47286\dots$\\
\bottomrule
\end{tabular}
\end{table}

\emph{The upper bounds.} By Lemma~\ref{lem:reduction}, $3\lambda_K\le Q_1(u,v)/N_1(u,v)$ for all $(u,v)\ne0$.
Table~\ref{tab:four} contains test functions for $q=99/100$ and $q=24/25$ and the terms of the two forms. All
numbers in it except those in the last line are exact.

\emph{The lower bound.} Let $q=39/40$, $\eps=1/40$ and $c=0.4831$. By Lemma~\ref{lem:walk} the second smallest
eigenvalue of $(Q_0,N_0)$ is at least $1-2\sqrt{q\eps}>0.68>c$. By Lemma~\ref{lem:reduction} it remains to show
that the form $Q_1-c\,N_1$ is positive definite. Let $z_k$ be the column with the entries $u_k$ and $v_k$, and let
$B$ be the diagonal matrix with the entries $1$ and $3$. Then
\begin{equation}\label{eq:blocks}
  Q_1-c\,N_1=\sum_{k=1}^4\mu(k)\,z_k^TA_kz_k-2q\sum_{k=1}^3\mu(k)\,z_k^TBz_{k+1}
\end{equation}
with
\begin{gather*}
  A_1=\begin{pmatrix}q+\frac12-c&0\\0&3(q+\frac32-c)\end{pmatrix},\qquad
  A_2=\begin{pmatrix}\frac54-c&-\frac34\\-\frac34&\frac{21}4-3c\end{pmatrix},\\
  A_3=\begin{pmatrix}\frac54-c&\frac34\\\frac34&\frac{21}4-3c\end{pmatrix},\qquad
  A_4=\begin{pmatrix}\eps+\frac12-c&0\\0&3(\eps+\frac32-c)\end{pmatrix}.
\end{gather*}
We complete the squares, first for $z_1$, then for $z_2$ and $z_3$. Since $q^2\mu(k)=q\eps\,\mu(k+1)$, this shows
that the form \eqref{eq:blocks} is positive definite if the matrices
\begin{equation}\label{eq:schur}
  S_1=A_1,\qquad S_{k+1}=A_{k+1}-q\eps\,BS_k^{-1}B\quad(k=1,2,3)
\end{equation}
are positive definite. For symmetric matrices we write $S\ge T$ if $S-T$ has no negative eigenvalue. If $S\ge T$
and $T$ is positive definite, then $S^{-1}\le T^{-1}$. So we may replace $S_k$ in \eqref{eq:schur} by a smaller
positive definite matrix $T_k$, and the result is a lower bound for $S_{k+1}$. For
$T=\bigl(\begin{smallmatrix}a&b\\ b&d\end{smallmatrix}\bigr)$ we have
\[
  BT^{-1}B=\frac1{ad-b^2}\begin{pmatrix}d&-3b\\-3b&9a\end{pmatrix}.
\]
Here $q\eps=0.024375$. The matrix $S_1=A_1$ is diagonal with the entries $0.9919$ and $5.9757$, and $A_4$ is
diagonal with the entries $0.0419$ and $3.1257$. In $A_2$ and $A_3$ we have $\frac54-c=0.7669$ and
$\frac{21}4-3c=3.8007$. The first step gives
\[
  S_2=A_2-q\eps\,BS_1^{-1}B
  =\begin{pmatrix}0.74232\dots&-0.75\\-0.75&3.76398\dots\end{pmatrix}
  \ge T_2=\begin{pmatrix}0.7423&-0.75\\-0.75&3.7639\end{pmatrix}.
\]
The determinant of $T_2$ is $2.2314\dots$, and the second step gives
\[
  S_3\ge A_3-q\eps\,BT_2^{-1}B
  =\begin{pmatrix}0.725785\dots&0.725422\dots\\0.725422\dots&3.727723\dots\end{pmatrix}
  \ge T_3=\begin{pmatrix}0.7257&0.7254\\0.7254&3.7277\end{pmatrix}.
\]
The last inequality holds because the difference has the diagonal entries $0.000085\dots$ and $0.000023\dots$ and
the entry $0.000022\dots$ beside them. The determinant of $T_3$ is $2.1789\dots$, and the third step gives
\[
  S_4\ge A_4-q\eps\,BT_3^{-1}B
  =\begin{pmatrix}0.000200\dots&0.024343\dots\\0.024343\dots&3.052638\dots\end{pmatrix}.
\]
This matrix is positive definite, because $0.0002\cdot3.05>0.0244^2$. So \eqref{eq:three} and
Theorem~\ref{thm:four} are proved.\qed

\medskip

The program \file{verify.py} proves Theorem~\ref{thm:four} in another way, without Lemma~\ref{lem:reduction}. It
applies elimination with fractions to the symmetric matrices with the entries $\pi(x)(L-c)(x,y)$, which have $24$
rows, and counts the negative pivots. By Sylvester's law of inertia this is the number of eigenvalues of $L$ below
$c$. The result is
\begin{align*}
  0.493292&<3\lambda_{K(0)}<0.493293,\\
  0.483111&<3\lambda_{K(3/98)}<0.483112,\\
  0.472848&<3\lambda_{K(3/49)}<0.472849 .
\end{align*}

\subsection{The reason}

If $\eps$ is very small, the label $4$ stands almost always at the last place, and the other three labels perform
the chain for $n=3$ with all entries $1/2$, for which $2\lambda_K=1/2$. The following expansion shows how
$3\lambda_K$ approaches $1/2$.

\begin{proposition}\label{prop:limit}
For $p_{14}=p_{24}=p_{34}=1-\eps$ and $p_{12}=p_{13}=p_{23}=1/2$ we have
\[
  3\lambda_K=\frac12-\frac23\,\eps-\frac49\,\eps^2+O(\eps^3)\qquad(\eps\to0),
\]
and for small $\eps>0$ the gap $\lambda_K$ agrees with a function that is analytic near $\eps=0$. Hence, if
$\eps_0>0$ is small enough and $p$ is the vector with $p_{14}=p_{24}=p_{34}=1-\eps_0$ and the other entries $1/2$,
the gap $\lambda_{K(t)}$ is strictly concave in $t$ near $t=0$.
\end{proposition}

\begin{proof}
The operator that belongs to $(Q_1,N_1)$ maps $z$ to the vector with the components $B^{-1}A_kz_k-qz_{k+1}-\eps
z_{k-1}$, where $z_0=z_5=0$ and $A_k$ is taken with $c=0$. Its characteristic polynomial is a polynomial in
$\eps$. For $\eps=0$ the operator is block triangular, and its eigenvalues are those of the matrices $B^{-1}A_k$:
they are $\frac32,\frac52$ for $k=1$, $1,2$ for $k=2$ and $k=3$, and $\frac12,\frac32$ for $k=4$. So $\frac12$ is
a simple eigenvalue, and near $\eps=0$ there is an analytic function $\lambda(\eps)$ with $\lambda(0)=\frac12$
that is an eigenvalue of $(Q_1,N_1)$, while all other eigenvalues are close to $1$ or larger. By
Lemmas~\ref{lem:reduction} and~\ref{lem:walk}, $3\lambda_K=\lambda(\eps)$ for small $\eps>0$.

We put $c=\lambda(\eps)=\frac12-\alpha\eps-\beta\eps^2+O(\eps^3)$ in \eqref{eq:schur}. For small $\eps$ the
matrices $S_1,S_2,S_3$ are
invertible, and so $\det S_4=0$. From $S_1=\bigl(\begin{smallmatrix}1&0\\0&6\end{smallmatrix}\bigr)+O(\eps)$ we get
\[
  S_2=\frac34\begin{pmatrix}1&-1\\-1&5\end{pmatrix}+O(\eps),\qquad BS_2^{-1}B=\begin{pmatrix}\frac53&1\\1&3\end{pmatrix}+O(\eps),
\]
and therefore
\[
  S_3=\frac34\begin{pmatrix}1&1\\1&5\end{pmatrix}+\eps\begin{pmatrix}\alpha-\frac53&-1\\-1&3\alpha-3\end{pmatrix}+O(\eps^2),\qquad
  BS_3^{-1}B=\begin{pmatrix}\frac53&-1\\-1&3\end{pmatrix}+O(\eps).
\]
So $S_4=A_4-(\eps-\eps^2)BS_3^{-1}B$ has the entries $(\alpha-\frac23)\eps+O(\eps^2)$ and $3+O(\eps)$ on the
diagonal and $\eps+O(\eps^2)$ beside it. Its determinant is $3(\alpha-\frac23)\eps+O(\eps^2)$, and this gives
$\alpha=\frac23$. With this value the second matrix in the formula for $S_3$ has all entries $-1$. Since
$S_3^{-1}$ maps the column $(1,1)^T$ to $(\frac43,0)^T+O(\eps)$, the upper left entry of $BS_3^{-1}B$ is
$\frac53+\frac{16}9\eps+O(\eps^2)$. Hence the upper left entry of $S_4$ is
\[
  \tfrac53\eps+\beta\eps^2-(\eps-\eps^2)\bigl(\tfrac53+\tfrac{16}9\eps\bigr)+O(\eps^3)=\bigl(\beta-\tfrac19\bigr)\eps^2+O(\eps^3).
\]
So $\det S_4=3(\beta-\frac19)\eps^2-\eps^2+O(\eps^3)$, and $\beta=\frac49$.

On the way from $p$ to $p_*$ we have $\eps=\eps_0+(\frac12-\eps_0)t$. The second derivative of $\lambda(\eps)$ at
$\eps_0$ is close to $-\frac89$ if $\eps_0$ is small, and so the second derivative of $\lambda_{K(t)}$ at $t=0$ is
negative.
\end{proof}

\section{Seven labels}\label{sec:seven}

\subsection{The vector}

Let now $n=7$, and let $p$ be the vector of Theorem~\ref{thm:seven}. With $q=99/100$ its entries $p_{ij}$ are, in
row $i=1,\dots,6$ and column $j=2,\dots,7$,
\[
\begin{array}{cccccc}
\frac12&q&q&q&q&q\\
&\frac12&\frac12&\frac12&q&q\\
&&\frac12&\frac12&\frac12&q\\
&&&\frac12&\frac12&q\\
&&&&\frac12&q\\
&&&&&\frac12
\end{array}
\]
The entries $p_{i,i+1}$ are $1/2$, and the entries do not decrease from left to right and from bottom to top. So
$p$ is regular. The entry $q$ of $p(t)$ is $\frac{99}{100}-\frac{49}{100}t$, and for $t=3/49$ it is $24/25$. We
show that
\begin{equation}\label{eq:seven}
  6\lambda_{K(0)}<0.13907\qquad\text{and}\qquad 6\lambda_{K(3/49)}>0.1391 .
\end{equation}
This proves Theorem~\ref{thm:seven}.

The labels $3,4,5$ play the same role. The set $W$ consists of the $840$ words with the letters
$1,2,6,7,\cc,\cc,\cc$. We multiply $\pi$ by a constant such that $\mu(w)=(q/(1-q))^{m(w)}$, where $m(w)$ is the
number of pairs $(i,j)$ among the ten pairs for which $i$ stands before $j$ in the orders $x$ with $w(x)=w$. So
$\mu(w)$ is a power of $99$ for $t=0$ and a power of $24$ for $t=3/49$.

\subsection{The upper bound}

If we read an order from right to left and replace every label $i$ by $8-i$, we get another order. This map does
not change the chain, since $p_{8-j,8-i}=p_{ij}$ for all $i<j$. It acts also on the words, and we write $w'$ for
the image of $w$. The file \file{verify.py} contains a function $h$ on $W$ with $h(w')=-h(w)$ for all $w$, whose
values are whole numbers between $-891$ and $891$. It is $0$ at the $24$ words with $w=w'$, and its values at the
other words are given by a list of $408$ numbers, one for each pair $w,w'$. For the function $f(x)=h(w(x))$ on all
$5040$ orders we have $\sum_x\pi(x)f(x)=0$, and with $q=99/100$
\begin{equation}\label{eq:rayleigh}
  \frac{\ip f{Lf}}{\ip ff}=0.139063\dots<0.13907 .
\end{equation}
The program evaluates this quotient with fractions, without rounding. By \eqref{eq:upper} this proves the first
inequality in \eqref{eq:seven}. How the function was found does not matter for the proof. It is a rounded
eigenfunction.

\subsection{The lower bound}

\begin{lemma}\label{lem:certificate}
Let $M$ be a real symmetric matrix. Let $G$ be a real square matrix of the same size and $D$ a diagonal matrix
with diagonal entries $1$ and $-1$ such that $E=M-GDG^T$ is strictly diagonally dominant with positive diagonal
entries. Then the form $z^TMz$ is positive definite on a subspace whose codimension is at most the number of
entries $-1$ of $D$.
\end{lemma}

\begin{proof}
A symmetric matrix that is strictly diagonally dominant with positive diagonal entries is positive definite. Let
$V$ be the subspace of all $z$ for which the $k$-th entry of $G^Tz$ is $0$ whenever the $k$-th diagonal entry of
$D$ is $-1$. For $z\in V$, $z\ne0$, we have $z^TMz=(G^Tz)^TD(G^Tz)+z^TEz\ge z^TEz>0$.
\end{proof}

Let $q=24/25$ and $c=0.1391$. We apply the lemma to the forms $10^4(Q_0-c\,N_0)$ and $10^4(Q_1-c\,N_1)$. As
coordinates we use the values $h(w)/s(w)$ in the first case and $u(w)/s(w)$, $v(w)/s(w)$ in the second, where
$s(w)$ is the integer part of $24^{(10-m(w))/2}$. In these coordinates the forms have matrices $M$ with whole
entries, one with $840$ and one with $1680$ rows. If the words are ordered by the place of the label $1$ and, for
the same place, by the order of the other letters, then all entries at a distance of more than $120$ from the
diagonal vanish, or more than $240$ in the second case. The program \file{verify.py} computes $G$ and $D$ by
elimination in floating point numbers and rounds the entries of $G$ to whole numbers. This step proves nothing,
and nothing has to be proved about it. Then the program computes $E=M-GDG^T$ in whole numbers, without rounding,
and tests that $E$ is strictly diagonally dominant with positive diagonal entries. The result is that $D$ has
exactly one entry $-1$ for the first form and none for the second.

So the second smallest eigenvalue of $(Q_0,N_0)$ and the smallest eigenvalue of $(Q_1,N_1)$ are larger than
$0.1391$. By Lemma~\ref{lem:reduction} this proves the second inequality in \eqref{eq:seven}, and the proof of
Theorem~\ref{thm:seven} is complete.\qed

\subsection{What rests on a computation}

The proof of Theorem~\ref{thm:seven} uses a computer in two places. The first is the quotient \eqref{eq:rayleigh},
a sum over $5040$ orders with six exchanges each. The second is the test of the two matrices $E$, for which about
$5\cdot10^7$ products of whole numbers are added. Both use whole numbers and fractions only. We have no proof that
a reader could check without a computer.

Two further programs confirm the result. The program \file{lower\_bound.cpp} proves the lower bound in
\eqref{eq:seven} again in whole numbers, for the matrix of $L$ with all $5040$ rows. It uses neither
Lemma~\ref{lem:reduction} nor any code of \file{verify.py}. It is not an ancillary file of this paper but part of
the repository \url{https://github.com/dylanireland/fill-stronger-gap-conjecture}, which also has the two Python
programs. The C++ program needs about $17$ seconds. The program \file{second\_check.py} computes the gap in
floating point numbers, also on all $5040$ orders. Table~\ref{tab:seven} shows the results. They prove nothing,
but they show the shape of the function: if one goes from $q$ close to $1$ down to $q=1/2$, the gap first grows,
has its maximum near $q=0.96$, and then falls.

\begin{table}
\centering
\caption{The number $6\lambda_K$ for the vector with the ten entries $q$ and eleven entries $1/2$, in floating
point arithmetic. The value for $q=0.5$ is $1-\cos(\pi/7)$. The number in the last column is for
$q=1-10^{-6}$.}\label{tab:seven}
\begin{tabular}{lccccc}
\toprule
$q$ & $0.5$ & $0.90$ & $0.94$ & $0.96$ & $0.97$\\
$6\lambda_K$ & $0.0990311$ & $0.1382736$ & $0.1390952$ & $0.1392066$ & $0.1391974$\\
\midrule
$q$ & $0.98$ & $0.99$ & $0.999$ & close to $1$ & \\
$6\lambda_K$ & $0.1391487$ & $0.1390632$ & $0.1389569$ & $0.1389435$ & \\
\bottomrule
\end{tabular}
\end{table}

\section{What is not known}\label{sec:open}

\emph{The monotonicity for $n=4,5,6$.} We do not know whether there is a regular vector with fewer than seven
labels for which the gap is not nonincreasing. A numerical search in floating point numbers that changes regular
vectors at random and keeps the improvements found none. This is not a proof, and such a search can miss examples.

\emph{The convexity for $n\ge5$.} For $n=5$ and $n=6$ we have no proof that it fails, but floating point numbers
leave little doubt. Let $p_{in}=q$ for all $i<n$, and let all other entries be $1/2$. For $q=0.99$, $0.975$,
$0.96$ the number $(n-1)\lambda_K$ is $0.291251$, $0.288638$, $0.285842$ if $n=5$, and $0.190424$, $0.189518$,
$0.188525$ if $n=6$. In both cases the middle value is larger than the mean of the other two.

\emph{Larger $n$.} The vector of Theorem~\ref{thm:seven} belongs to a family. For $n\ge6$ and $1/2<q<1$ let
$p_{ij}=q$ for the pairs $(1,j)$ with $j\ge3$, the pairs $(i,n)$ with $i\le n-2$, and the pair $(2,n-1)$, and let
$p_{ij}=1/2$ for all other pairs $i<j$. These vectors are regular. Table~\ref{tab:family} shows that for larger
$n$ the effect seems to become larger. For $n\ge9$ the numbers in it are only the second smallest eigenvalues of
$L$ on the functions that depend on nothing but the places of the labels $1,2,n-1,n$. This is an upper bound for
$(n-1)\lambda_K$. For $n=7$ and $n=8$ the computation on all orders gave the same values. We expect that the
monotonicity fails for every $n\ge7$, but we have no proof.

\begin{table}
\centering
\caption{The family of Section~\ref{sec:open} in floating point arithmetic: a value of $q$ and the amount by which
the second smallest eigenvalue of $L$ at $q$ is larger than at $1-10^{-6}$. For $n\ge9$ only functions of the
places of four labels are used.}\label{tab:family}
\begin{tabular}{lccccccc}
\toprule
$n$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$\\
\midrule
$q$ & $0.96$ & $0.92$ & $0.84$ & $0.84$ & $0.80$ & $0.75$ & $0.75$\\
larger by & $0.19\,\%$ & $1.09\,\%$ & $2.05\,\%$ & $2.80\,\%$ & $3.40\,\%$ & $3.70\,\%$ & $4.07\,\%$\\
\bottomrule
\end{tabular}
\end{table}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python and need no other packages.

The program \file{verify.py} proves the inequalities for $n=4$ after the proof of Theorem~\ref{thm:four} and both
inequalities in \eqref{eq:seven}. This takes about five seconds. For $n=7$ it also compares the matrices of $Q_0$
and $Q_1$ with formula \eqref{eq:form} on all $5040$ orders for random functions.

The program \file{second\_check.py} shares no code with it and takes about half a minute. With fractions it checks
all numbers in Table~\ref{tab:four}, the matrices $T_2$ and $T_3$, and the expansion in
Proposition~\ref{prop:limit}. In floating point numbers it computes Tables~\ref{tab:seven} and~\ref{tab:family}
and the numbers for $n=5$ and $n=6$ in Section~\ref{sec:open}. It also computes the two gaps in item (a) of Fill's
list, in order to test that the chain is the same as in \cite{Fill}.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's
direction. The author takes full responsibility for the contents.

\end{document}